\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[margin=26mm,top=23mm,bottom=25mm,footskip=14mm]{geometry}
\usepackage{amsmath,amssymb,mathpazo,booktabs,microtype,tikz}
\usepackage{titlesec,hyperref}
\definecolor{blue}{HTML}{185573}
\definecolor{rust}{HTML}{B45417}
\definecolor{green}{HTML}{006955}
\hypersetup{colorlinks,linkcolor=blue,citecolor=blue,urlcolor=blue,
 pdftitle={Optimal entanglement-assisted transmission of one bit under an energy constraint},
 pdfauthor={Brian McCallion}}
\renewcommand{\thesection}{\Roman{section}}
\renewcommand{\thesubsection}{\Alph{subsection}}
\titleformat{\section}{\normalfont\bfseries\large\centering}{\thesection.}{.6em}{}
\titleformat{\subsection}{\normalfont\bfseries}{\thesubsection.}{.5em}{}
\titlespacing*{\section}{0pt}{2.0ex plus .6ex}{1.1ex}
\titlespacing*{\subsection}{0pt}{1.6ex plus .4ex}{.55ex}
\newcommand{\bl}[1]{\textbf{#1}}
\newcommand{\tr}{\operatorname{Tr}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\spann}{\operatorname{span}}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\pr}[1]{\lvert #1\rangle\!\langle #1\rvert}
\newcommand{\avg}{\bar q}
\newcommand{\es}{e_{\star}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\A}[1]{\mathcal{#1}}
\newcommand{\pfend}{\unskip\nobreak\hfill\(\square\)}
\newcommand{\score}{p_{\rm succ}}
\begin{document}
\raggedbottom
\setlength{\abovedisplayskip}{7pt plus 1pt minus 1pt}
\setlength{\belowdisplayskip}{7pt plus 1pt minus 1pt}
\begin{center}
{\Large\bfseries Optimal entanglement-assisted transmission of one bit\\[3pt]
under an energy constraint\par}
\vspace{10pt}
{\large Brian McCallion\par}
{\itshape Independent researcher, Limerick, Ireland\par}
{\small\href{https://orcid.org/0009-0004-1442-1743}{ORCID 0009-0004-1442-1743}\par}
\end{center}
\begin{abstract}
We determine the maximum probability of transmitting a uniform bit when a quantum signal has bounded probability of leaving a fixed ground state. With unrestricted entanglement, a qubit signal and two shared qutrits attain the optimum. Perfect transmission first occurs at $\sqrt2-1$ in units of the energy gap. Under separate caps on the two inputs we also obtain the exact curve when either party has at most two local levels, allowing arbitrary signal dimension. The perfect-transmission threshold then rises to $2\sqrt3-3$. At a quarter unit the optimal success probability falls from $95\%$ to approximately $93.808532\%$. A cap on the mean energy alone restores the unrestricted curve with two shared qubits. For separate positive caps up to $\sqrt2-1$, a shared state of Schmidt number two can attain the unrestricted optimum with three levels for the sender and four for the receiver, and these dimensions are minimal when shared classical records are counted.
\end{abstract}

\section{Introduction}

A qubit can carry a classical bit perfectly if its two preparations are orthogonal. Requiring both preparations to have large overlap with one ground state makes this impossible below a half-unit of excitation when the devices share only classical correlations~\cite{VH,DA}. With entanglement the receiver sees a larger system. The two signal states can then be identical, as can the two states of the receiver's memory, while the joint states are perfectly distinguishable. How little excitation is needed to achieve this?

The energy-constrained prepare-and-measure model of Van Himbeeck \textit{et al.}~\cite{VH} places a physical constraint on the transmitted states while leaving their dimension open. D'Avino \textit{et al.}~\cite{DA} found a numerical advantage for entangled devices and conjectured that a qubit signal assisted by a $3\times3$ shared state suffices for the optimal binary correlator. Roch i Carceller and Tavakoli~\cite{RT} constructed an achievable curve using two shared qutrits and a qutrit signal. Ranu \textit{et al.}~\cite{RWAF} obtained certified upper bounds by semidefinite relaxation, leaving an interval between the construction and the dimension-independent bound.

We close this interval with a bound on the trace distance between two extensions of the same memory state. The proof rescales one measurement subspace and its orthogonal complement by reciprocal operators. This yields a single correction that works for both signs of the state difference. A qubit implementation reaches the curve of Ref.~\cite{RT} at every budget, establishing the conjecture in Sec.~3 of Ref.~\cite{DA}. The equality conditions determine the cost of retaining a shared classical decision. A separate extremal argument proves optimality of the two-qubit strategies of Refs.~\cite{DA,RT} even for arbitrarily large signal spaces.

\section{Setting and results}\label{sec:model}

Alice and Bob initially share a state $\sigma_{AB}$. Given a uniform bit $h\in\{0,1\}$, Alice applies a quantum channel $\Phi_h:A\to S$ and sends $S$. Bob performs one binary measurement on
\[
  \rho_h=(\Phi_h\otimes\operatorname{id}_B)(\sigma_{AB}).
\]
We allow arbitrary tensor-product Hilbert spaces, trace-class states and trace-preserving completely positive maps on states. Fix a unit vector $\ket{0}\in S$ and write
\[
 P=\pr{0}_S\otimes I_B,\quad Q=I-P,\quad
 q_h=\tr(Q\rho_h),\quad \avg=(q_0+q_1)/2.
\]
We impose the separate caps $q_0,q_1\le e$ or the single mean cap $\avg\le e$. They apply to the actual preparations, averaged over any internal randomness. We take $0\le e\le1$. For a self-adjoint signal Hamiltonian $H$ with nondegenerate ground energy zero and gap one, $H\otimes I_B\ge Q$ in the quadratic-form sense. Spectral integration gives $q_h\le\langle H\rangle_h$ also for unbounded $H$ and finite-energy states. The bounds thus apply to such energy constraints. The qubit Hamiltonian $\pr{1}$ suffices for attainment. Two orthogonal ground states would allow perfect transmission at zero energy.

Put $\Delta=\rho_0-\rho_1$ and $D=\norm{\Delta}_1/2$. For a binary effect $0\le L\le I$ the difference in probabilities of outcome zero is $\tr(L\Delta)$. Its maximum is $D$, attained by the positive spectral projection of $\Delta$~\cite{Watrous}. Hence the best success probability is $(1+D)/2$ and the largest $|E_0-E_1|$ is $2D$ for $E_h=2p(0|h)-1$.

\noindent\bl{Theorem 1 (optimal transmission).} Under either energy constraint the maximum trace distance is
\begin{equation}
 \begin{split}
 F(e)&=\min\left\{1,\ \inf_{0<a<1}\,[a(1-e)+b(a)e]\right\},\\
 b(a)&=\tfrac12\left(a+a^{-1}+
         \sqrt{(a-a^{-1})^2+4(1-a)^2}\right).
 \end{split}
 \label{eq:F}
\end{equation}
Perfect transmission first becomes possible at $\es=\sqrt2-1$. A qubit signal and a pure shared state on $\mathbb C^3\otimes\mathbb C^3$ attain the maximum with separate input caps. The reduced signal state can be chosen independent of $h$.

Figure~\ref{fig:score} compares the optimum with the separable-resource bound $\score^{\rm sep}=\tfrac12+\sqrt{e(1-e)}$ for $0\le e\le1/2$~\cite{VH,DA}. For example, at $e=1/4$ entanglement improves the success probability from $(2+\sqrt3)/4$ to $19/20$.
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\footnotesize, line join=round]
\begin{scope}[x=11.6cm,y=7.1cm]
\node[anchor=west,font=\small] at (-.046,1.055) {\textbf{(a)}\quad Probability of success};
\foreach \p in {0.5,0.6,0.7,0.8,0.9,1.0}{
 \draw[black!14] (0,\p)--(.5,\p);
 \node[left] at (0,\p) {\p};}
\draw[black!75] (0,1.015)--(0,.5)--(.5,.5);
\foreach \e in {0,0.1,0.2,0.3,0.4,0.5}{
 \draw (\e,.5)--(\e,.49) node[below] {\e};}
\draw[black!50,densely dotted] (.41421356,.5)--(.41421356,1);
\draw[blue,line width=1.15pt] plot coordinates { (0.00000000,0.50000000) (0.00002500,0.50500000) (0.00010000,0.50999997) (0.00022500,0.51499985)
(0.00039999,0.51999953) (0.00062496,0.52499885) (0.00089991,0.52999762) (0.00122480,0.53499561)
(0.00159960,0.53999254) (0.00202429,0.54498811) (0.00249880,0.54998195) (0.00302308,0.55497369)
(0.00359705,0.55996290) (0.00422062,0.56494913) (0.00489369,0.56993189) (0.00561614,0.57491066)
(0.00638783,0.57988491) (0.00720861,0.58485404) (0.00807831,0.58981745) (0.00899675,0.59477453)
(0.00996370,0.59972461) (0.01097895,0.60466702) (0.01204224,0.60960106) (0.01315331,0.61452602)
(0.01431186,0.61944116) (0.01551759,0.62434574) (0.01677016,0.62923897) (0.01806922,0.63412009)
(0.01941439,0.63898830) (0.02080528,0.64384280) (0.02224147,0.64868278) (0.02372252,0.65350741)
(0.02524796,0.65831587) (0.02681732,0.66310733) (0.02843010,0.66788095) (0.03008576,0.67263590)
(0.03178377,0.67737133) (0.03352356,0.68208641) (0.03530455,0.68678031) (0.03712614,0.69145219)
(0.03898771,0.69610123) (0.04088861,0.70072660) (0.04282820,0.70532749) (0.04480579,0.70990309)
(0.04682071,0.71445261) (0.04887225,0.71897525) (0.05095969,0.72347024) (0.05308230,0.72793681)
(0.05523933,0.73237423) (0.05743003,0.73678174) (0.05965362,0.74115862) (0.06190932,0.74550418)
(0.06419635,0.74981772) (0.06651390,0.75409856) (0.06886116,0.75834606) (0.07123733,0.76255957)
(0.07364156,0.76673849) (0.07607304,0.77088221) (0.07853093,0.77499015) (0.08101438,0.77906177)
(0.08352257,0.78309651) (0.08605463,0.78709388) (0.08860972,0.79105337) (0.09118700,0.79497452)
(0.09378561,0.79885688) (0.09640470,0.80270001) (0.09904342,0.80650352) (0.10170093,0.81026703)
(0.10437638,0.81399017) (0.10706893,0.81767261) (0.10977774,0.82131404) (0.11250197,0.82491416)
(0.11524080,0.82847270) (0.11799341,0.83198943) (0.12075897,0.83546411) (0.12353668,0.83889654)
(0.12632573,0.84228655) (0.12912533,0.84563397) (0.13193469,0.84893866) (0.13475303,0.85220052)
(0.13757958,0.85541944) (0.14041359,0.85859535) (0.14325431,0.86172819) (0.14610099,0.86481794)
(0.14895291,0.86786456) (0.15180936,0.87086808) (0.15466962,0.87382851) (0.15753301,0.87674588)
(0.16039883,0.87962026) (0.16326644,0.88245173) (0.16613515,0.88524037) (0.16900434,0.88798629)
(0.17187338,0.89068962) (0.17474163,0.89335050) (0.17760851,0.89596907) (0.18047341,0.89854552)
(0.18333576,0.90108002) (0.18619500,0.90357278) (0.18905057,0.90602399) (0.19190193,0.90843389)
(0.19474857,0.91080271) (0.19758996,0.91313069) (0.20042562,0.91541809) (0.20325507,0.91766518)
(0.20607782,0.91987224) (0.20889342,0.92203955) (0.21170144,0.92416741) (0.21450144,0.92625614)
(0.21729300,0.92830603) (0.22007573,0.93031742) (0.22284923,0.93229063) (0.22561312,0.93422600)
(0.22836705,0.93612388) (0.23111066,0.93798461) (0.23384360,0.93980854) (0.23656557,0.94159604)
(0.23927623,0.94334748) (0.24197528,0.94506321) (0.24466245,0.94674363) (0.24733744,0.94838910)
(0.25000000,0.95000000) (0.25264986,0.95157672) (0.25528678,0.95311966) (0.25791053,0.95462919)
(0.26052089,0.95610571) (0.26311763,0.95754961) (0.26570057,0.95896129) (0.26826951,0.96034115)
(0.27082426,0.96168959) (0.27336466,0.96300699) (0.27589054,0.96429377) (0.27840175,0.96555032)
(0.28089814,0.96677703) (0.28337959,0.96797432) (0.28584596,0.96914257) (0.28829713,0.97028219)
(0.29073300,0.97139356) (0.29315347,0.97247710) (0.29555844,0.97353319) (0.29794782,0.97456222)
(0.30032154,0.97556459) (0.30267953,0.97654069) (0.30502172,0.97749090) (0.30734805,0.97841562)
(0.30965848,0.97931521) (0.31195296,0.98019007) (0.31423144,0.98104058) (0.31649391,0.98186711)
(0.31874034,0.98267002) (0.32097069,0.98344971) (0.32318497,0.98420652) (0.32538315,0.98494083)
(0.32756525,0.98565300) (0.32973125,0.98634338) (0.33188116,0.98701234) (0.33401500,0.98766022)
(0.33613277,0.98828737) (0.33823450,0.98889414) (0.34032022,0.98948087) (0.34238994,0.99004790)
(0.34444371,0.99059556) (0.34648155,0.99112418) (0.34850350,0.99163409) (0.35050962,0.99212562)
(0.35249993,0.99259908) (0.35447450,0.99305479) (0.35643338,0.99349306) (0.35837661,0.99391420)
(0.36030426,0.99431851) (0.36221638,0.99470631) (0.36411305,0.99507788) (0.36599432,0.99543351)
(0.36786027,0.99577350) (0.36971095,0.99609814) (0.37154646,0.99640769) (0.37336685,0.99670246)
(0.37517221,0.99698269) (0.37696262,0.99724868) (0.37873814,0.99750068) (0.38049888,0.99773896)
(0.38224490,0.99796378) (0.38397629,0.99817538) (0.38569314,0.99837404) (0.38739553,0.99855998)
(0.38908356,0.99873346) (0.39075730,0.99889473) (0.39241687,0.99904400) (0.39406233,0.99918153)
(0.39569379,0.99930753) (0.39731134,0.99942224) (0.39891507,0.99952588) (0.40050508,0.99961867)
(0.40208147,0.99970082) (0.40364432,0.99977255) (0.40519374,0.99983407) (0.40672981,0.99988558)
(0.40825265,0.99992728) (0.40976235,0.99995938) (0.41125900,0.99998207) (0.41274271,0.99999555)
(0.41421356,1.00000000) (0.41635822,1.00000000) (0.41850288,1.00000000) (0.42064755,1.00000000)
(0.42279221,1.00000000) (0.42493687,1.00000000) (0.42708153,1.00000000) (0.42922619,1.00000000)
(0.43137085,1.00000000) (0.43351551,1.00000000) (0.43566017,1.00000000) (0.43780483,1.00000000)
(0.43994949,1.00000000) (0.44209415,1.00000000) (0.44423882,1.00000000) (0.44638348,1.00000000)
(0.44852814,1.00000000) (0.45067280,1.00000000) (0.45281746,1.00000000) (0.45496212,1.00000000)
(0.45710678,1.00000000) (0.45925144,1.00000000) (0.46139610,1.00000000) (0.46354076,1.00000000)
(0.46410162,1.00000000) (0.46568542,1.00000000) (0.46783009,1.00000000) (0.46997475,1.00000000)
(0.47211941,1.00000000) (0.47426407,1.00000000) (0.47640873,1.00000000) (0.47855339,1.00000000)
(0.48069805,1.00000000) (0.48284271,1.00000000) (0.48498737,1.00000000) (0.48713203,1.00000000)
(0.48927670,1.00000000) (0.49142136,1.00000000) (0.49356602,1.00000000) (0.49571068,1.00000000)
(0.49785534,1.00000000) (0.50000000,1.00000000) };
\draw[rust, densely dashed,line width=.9pt] plot coordinates { (0.00000000,0.50000000) (0.00002500,0.50499995) (0.00010000,0.50999960) (0.00022500,0.51499862)
(0.00039999,0.51999665) (0.00062496,0.52499328) (0.00089991,0.52998810) (0.00122480,0.53498064)
(0.00159960,0.53997044) (0.00202429,0.54495696) (0.00249880,0.54993967) (0.00302308,0.55491802)
(0.00359705,0.55989140) (0.00422062,0.56485921) (0.00489369,0.56982081) (0.00561614,0.57477555)
(0.00638783,0.57972274) (0.00720861,0.58466170) (0.00807831,0.58959172) (0.00899675,0.59451206)
(0.00996370,0.59942199) (0.01097895,0.60432074) (0.01204224,0.60920756) (0.01315331,0.61408167)
(0.01431186,0.61894228) (0.01551759,0.62378859) (0.01677016,0.62861981) (0.01806922,0.63343513)
(0.01941439,0.63823374) (0.02080528,0.64301484) (0.02224147,0.64777759) (0.02372252,0.65252121)
(0.02524796,0.65724487) (0.02681732,0.66194776) (0.02843010,0.66662908) (0.03008576,0.67128804)
(0.03178377,0.67592383) (0.03352356,0.68053567) (0.03530455,0.68512279) (0.03712614,0.68968441)
(0.03898771,0.69421978) (0.04088861,0.69872815) (0.04282820,0.70320878) (0.04480579,0.70766097)
(0.04682071,0.71208399) (0.04887225,0.71647716) (0.05095969,0.72083980) (0.05308230,0.72517125)
(0.05523933,0.72947088) (0.05743003,0.73373805) (0.05965362,0.73797216) (0.06190932,0.74217262)
(0.06419635,0.74633886) (0.06651390,0.75047034) (0.06886116,0.75456653) (0.07123733,0.75862692)
(0.07364156,0.76265103) (0.07607304,0.76663838) (0.07853093,0.77058855) (0.08101438,0.77450110)
(0.08352257,0.77837564) (0.08605463,0.78221179) (0.08860972,0.78600919) (0.09118700,0.78976752)
(0.09378561,0.79348645) (0.09640470,0.79716572) (0.09904342,0.80080503) (0.10170093,0.80440417)
(0.10437638,0.80796289) (0.10706893,0.81148100) (0.10977774,0.81495832) (0.11250197,0.81839470)
(0.11524080,0.82179000) (0.11799341,0.82514410) (0.12075897,0.82845690) (0.12353668,0.83172834)
(0.12632573,0.83495836) (0.12912533,0.83814693) (0.13193469,0.84129402) (0.13475303,0.84439965)
(0.13757958,0.84746383) (0.14041359,0.85048660) (0.14325431,0.85346803) (0.14610099,0.85640818)
(0.14895291,0.85930716) (0.15180936,0.86216506) (0.15466962,0.86498201) (0.15753301,0.86775815)
(0.16039883,0.87049364) (0.16326644,0.87318864) (0.16613515,0.87584333) (0.16900434,0.87845792)
(0.17187338,0.88103261) (0.17474163,0.88356762) (0.17760851,0.88606319) (0.18047341,0.88851955)
(0.18333576,0.89093698) (0.18619500,0.89331572) (0.18905057,0.89565607) (0.19190193,0.89795830)
(0.19474857,0.90022272) (0.19758996,0.90244961) (0.20042562,0.90463931) (0.20325507,0.90679212)
(0.20607782,0.90890838) (0.20889342,0.91098841) (0.21170144,0.91303256) (0.21450144,0.91504118)
(0.21729300,0.91701461) (0.22007573,0.91895321) (0.22284923,0.92085735) (0.22561312,0.92272739)
(0.22836705,0.92456369) (0.23111066,0.92636665) (0.23384360,0.92813662) (0.23656557,0.92987399)
(0.23927623,0.93157915) (0.24197528,0.93325247) (0.24466245,0.93489435) (0.24733744,0.93650517)
(0.25000000,0.93808532) (0.25264986,0.93963519) (0.25528678,0.94115518) (0.25791053,0.94264567)
(0.26052089,0.94410705) (0.26311763,0.94553973) (0.26570057,0.94694408) (0.26826951,0.94832050)
(0.27082426,0.94966938) (0.27336466,0.95099111) (0.27589054,0.95228608) (0.27840175,0.95355467)
(0.28089814,0.95479727) (0.28337959,0.95601427) (0.28584596,0.95720603) (0.28829713,0.95837295)
(0.29073300,0.95951540) (0.29315347,0.96063376) (0.29555844,0.96172839) (0.29794782,0.96279966)
(0.30032154,0.96384796) (0.30267953,0.96487363) (0.30502172,0.96587704) (0.30734805,0.96685854)
(0.30965848,0.96781850) (0.31195296,0.96875727) (0.31423144,0.96967518) (0.31649391,0.97057260)
(0.31874034,0.97144985) (0.32097069,0.97230728) (0.32318497,0.97314522) (0.32538315,0.97396401)
(0.32756525,0.97476397) (0.32973125,0.97554541) (0.33188116,0.97630868) (0.33401500,0.97705407)
(0.33613277,0.97778190) (0.33823450,0.97849248) (0.34032022,0.97918612) (0.34238994,0.97986311)
(0.34444371,0.98052375) (0.34648155,0.98116833) (0.34850350,0.98179715) (0.35050962,0.98241048)
(0.35249993,0.98300861) (0.35447450,0.98359182) (0.35643338,0.98416037) (0.35837661,0.98471454)
(0.36030426,0.98525460) (0.36221638,0.98578079) (0.36411305,0.98629339) (0.36599432,0.98679264)
(0.36786027,0.98727880) (0.36971095,0.98775211) (0.37154646,0.98821281) (0.37336685,0.98866114)
(0.37517221,0.98909734) (0.37696262,0.98952163) (0.37873814,0.98993425) (0.38049888,0.99033541)
(0.38224490,0.99072535) (0.38397629,0.99110426) (0.38569314,0.99147238) (0.38739553,0.99182989)
(0.38908356,0.99217703) (0.39075730,0.99251397) (0.39241687,0.99284093) (0.39406233,0.99315809)
(0.39569379,0.99346566) (0.39731134,0.99376381) (0.39891507,0.99405274) (0.40050508,0.99433263)
(0.40208147,0.99460365) (0.40364432,0.99486599) (0.40519374,0.99511981) (0.40672981,0.99536528)
(0.40825265,0.99560258) (0.40976235,0.99583186) (0.41125900,0.99605328) (0.41274271,0.99626701)
(0.41421356,0.99647319) (0.41635822,0.99676366) (0.41850288,0.99704202) (0.42064755,0.99730825)
(0.42279221,0.99756230) (0.42493687,0.99780414) (0.42708153,0.99803371) (0.42922619,0.99825098)
(0.43137085,0.99845589) (0.43351551,0.99864839) (0.43566017,0.99882841) (0.43780483,0.99899591)
(0.43994949,0.99915081) (0.44209415,0.99929304) (0.44423882,0.99942253) (0.44638348,0.99953921)
(0.44852814,0.99964297) (0.45067280,0.99973374) (0.45281746,0.99981141) (0.45496212,0.99987589)
(0.45710678,0.99992707) (0.45925144,0.99996482) (0.46139610,0.99998901) (0.46354076,0.99999953)
(0.46410162,1.00000000) (0.46568542,1.00000000) (0.46783009,1.00000000) (0.46997475,1.00000000)
(0.47211941,1.00000000) (0.47426407,1.00000000) (0.47640873,1.00000000) (0.47855339,1.00000000)
(0.48069805,1.00000000) (0.48284271,1.00000000) (0.48498737,1.00000000) (0.48713203,1.00000000)
(0.48927670,1.00000000) (0.49142136,1.00000000) (0.49356602,1.00000000) (0.49571068,1.00000000)
(0.49785534,1.00000000) (0.50000000,1.00000000) };
\draw[black,dotted,line width=.85pt] plot coordinates { (0.00000000,0.50000000) (0.00002500,0.50499994) (0.00010000,0.50999948) (0.00022500,0.51499821)
(0.00039999,0.51999568) (0.00062496,0.52499142) (0.00089991,0.52998492) (0.00122480,0.53497565)
(0.00159960,0.53996305) (0.00202429,0.54494654) (0.00249880,0.54992553) (0.00302308,0.55489938)
(0.00359705,0.55986745) (0.00422062,0.56482906) (0.00489369,0.56978354) (0.00561614,0.57473017)
(0.00638783,0.57966823) (0.00720861,0.58459698) (0.00807831,0.58951567) (0.00899675,0.59442354)
(0.00996370,0.59931981) (0.01097895,0.60420370) (0.01204224,0.60907439) (0.01315331,0.61393110)
(0.01431186,0.61877302) (0.01551759,0.62359932) (0.01677016,0.62840919) (0.01806922,0.63320180)
(0.01941439,0.63797634) (0.02080528,0.64273199) (0.02224147,0.64746792) (0.02372252,0.65218331)
(0.02524796,0.65687735) (0.02681732,0.66154924) (0.02843010,0.66619816) (0.03008576,0.67082333)
(0.03178377,0.67542395) (0.03352356,0.67999926) (0.03530455,0.68454848) (0.03712614,0.68907086)
(0.03898771,0.69356566) (0.04088861,0.69803215) (0.04282820,0.70246961) (0.04480579,0.70687734)
(0.04682071,0.71125467) (0.04887225,0.71560092) (0.05095969,0.71991544) (0.05308230,0.72419761)
(0.05523933,0.72844682) (0.05743003,0.73266246) (0.05965362,0.73684397) (0.06190932,0.74099078)
(0.06419635,0.74510238) (0.06651390,0.74917825) (0.06886116,0.75321790) (0.07123733,0.75722086)
(0.07364156,0.76118668) (0.07607304,0.76511494) (0.07853093,0.76900524) (0.08101438,0.77285720)
(0.08352257,0.77667047) (0.08605463,0.78044470) (0.08860972,0.78417959) (0.09118700,0.78787485)
(0.09378561,0.79153022) (0.09640470,0.79514545) (0.09904342,0.79872031) (0.10170093,0.80225462)
(0.10437638,0.80574819) (0.10706893,0.80920087) (0.10977774,0.81261252) (0.11250197,0.81598304)
(0.11524080,0.81931233) (0.11799341,0.82260032) (0.12075897,0.82584696) (0.12353668,0.82905223)
(0.12632573,0.83221610) (0.12912533,0.83533860) (0.13193469,0.83841975) (0.13475303,0.84145959)
(0.13757958,0.84445819) (0.14041359,0.84741563) (0.14325431,0.85033200) (0.14610099,0.85320744)
(0.14895291,0.85604205) (0.15180936,0.85883600) (0.15466962,0.86158945) (0.15753301,0.86430256)
(0.16039883,0.86697554) (0.16326644,0.86960859) (0.16613515,0.87220191) (0.16900434,0.87475575)
(0.17187338,0.87727035) (0.17474163,0.87974596) (0.17760851,0.88218284) (0.18047341,0.88458128)
(0.18333576,0.88694155) (0.18619500,0.88926395) (0.18905057,0.89154879) (0.19190193,0.89379637)
(0.19474857,0.89600702) (0.19758996,0.89818108) (0.20042562,0.90031887) (0.20325507,0.90242073)
(0.20607782,0.90448702) (0.20889342,0.90651809) (0.21170144,0.90851431) (0.21450144,0.91047603)
(0.21729300,0.91240363) (0.22007573,0.91429748) (0.22284923,0.91615796) (0.22561312,0.91798546)
(0.22836705,0.91978035) (0.23111066,0.92154302) (0.23384360,0.92327387) (0.23656557,0.92497329)
(0.23927623,0.92664167) (0.24197528,0.92827940) (0.24466245,0.92988689) (0.24733744,0.93146452)
(0.25000000,0.93301270) (0.25264986,0.93453183) (0.25528678,0.93602229) (0.25791053,0.93748450)
(0.26052089,0.93891885) (0.26311763,0.94032573) (0.26570057,0.94170553) (0.26826951,0.94305866)
(0.27082426,0.94438551) (0.27336466,0.94568646) (0.27589054,0.94696191) (0.27840175,0.94821224)
(0.28089814,0.94943784) (0.28337959,0.95063910) (0.28584596,0.95181638) (0.28829713,0.95297008)
(0.29073300,0.95410057) (0.29315347,0.95520821) (0.29555844,0.95629338) (0.29794782,0.95735644)
(0.30032154,0.95839777) (0.30267953,0.95941771) (0.30502172,0.96041663) (0.30734805,0.96139487)
(0.30965848,0.96235279) (0.31195296,0.96329074) (0.31423144,0.96420905) (0.31649391,0.96510807)
(0.31874034,0.96598813) (0.32097069,0.96684955) (0.32318497,0.96769268) (0.32538315,0.96851783)
(0.32756525,0.96932532) (0.32973125,0.97011547) (0.33188116,0.97088858) (0.33401500,0.97164497)
(0.33613277,0.97238494) (0.33823450,0.97310879) (0.34032022,0.97381681) (0.34238994,0.97450929)
(0.34444371,0.97518653) (0.34648155,0.97584880) (0.34850350,0.97649639) (0.35050962,0.97712957)
(0.35249993,0.97774861) (0.35447450,0.97835377) (0.35643338,0.97894532) (0.35837661,0.97952353)
(0.36030426,0.98008864) (0.36221638,0.98064090) (0.36411305,0.98118057) (0.36599432,0.98170788)
(0.36786027,0.98222307) (0.36971095,0.98272639) (0.37154646,0.98321805) (0.37336685,0.98369830)
(0.37517221,0.98416735) (0.37696262,0.98462542) (0.37873814,0.98507274) (0.38049888,0.98550951)
(0.38224490,0.98593594) (0.38397629,0.98635224) (0.38569314,0.98675861) (0.38739553,0.98715525)
(0.38908356,0.98754235) (0.39075730,0.98792011) (0.39241687,0.98828872) (0.39406233,0.98864835)
(0.39569379,0.98899920) (0.39731134,0.98934143) (0.39891507,0.98967524) (0.40050508,0.99000078)
(0.40208147,0.99031822) (0.40364432,0.99062774) (0.40519374,0.99092950) (0.40672981,0.99122365)
(0.40825265,0.99151035) (0.40976235,0.99178976) (0.41125900,0.99206202) (0.41274271,0.99232729)
(0.41421356,0.99258572) (0.41635822,0.99295441) (0.41850288,0.99331351) (0.42064755,0.99366303)
(0.42279221,0.99400299) (0.42493687,0.99433342) (0.42708153,0.99465432) (0.42922619,0.99496572)
(0.43137085,0.99526764) (0.43351551,0.99556010) (0.43566017,0.99584311) (0.43780483,0.99611668)
(0.43994949,0.99638084) (0.44209415,0.99663559) (0.44423882,0.99688096) (0.44638348,0.99711696)
(0.44852814,0.99734359) (0.45067280,0.99756088) (0.45281746,0.99776883) (0.45496212,0.99796746)
(0.45710678,0.99815677) (0.45925144,0.99833679) (0.46139610,0.99850751) (0.46354076,0.99866895)
(0.46410162,0.99870964) (0.46568542,0.99882112) (0.46783009,0.99896402) (0.46997475,0.99909767)
(0.47211941,0.99922207) (0.47426407,0.99933722) (0.47640873,0.99944314) (0.47855339,0.99953983)
(0.48069805,0.99962730) (0.48284271,0.99970554) (0.48498737,0.99977457) (0.48713203,0.99983439)
(0.48927670,0.99988500) (0.49142136,0.99992640) (0.49356602,0.99995860) (0.49571068,0.99998160)
(0.49785534,0.99999540) (0.50000000,1.00000000) };
\fill[blue] (.25,.95) circle (1.7pt);
\node[anchor=south east,text=blue,inner sep=1pt] at (.249,.959) {$0.95$};
\draw[blue,line width=1.15pt] (.155,.729)--(.207,.729) node[right] {Unrestricted};
\draw[rust,densely dashed,line width=.9pt] (.155,.666)--(.207,.666) node[right] {Two levels};
\draw[black,line width=.85pt,dotted] (.155,.603)--(.207,.603) node[right] {Separable};
\node at (.25,.395) {Energy cap $e$};
\end{scope}
\begin{scope}[shift={(7.75cm,0)},x=11.6cm,y=1.775cm]
\node[anchor=west,font=\small] at (-.046,4.22) {\textbf{(b)}\quad Gain in percentage points};
\foreach \p/\l in {2/0,2.5/0.5,3/1.0,3.5/1.5,4/2.0}{
 \draw[black!14] (0,\p)--(.5,\p);
 \node[left] at (0,\p) {\l};}
\draw[black!75] (0,4.06)--(0,2)--(.5,2);
\foreach \e in {0,0.1,0.2,0.3,0.4,0.5}{
 \draw (\e,2)--(\e,1.96) node[below] {\e};}
\draw[black!50,densely dotted] (.41421356,2)--(.41421356,4);
\draw[black!50,densely dotted] (.46410162,2)--(.46410162,4);
\node[right] at (.458,3.9) {$e_2$};
\node[left] at (.411,3.9) {$e_{\star}$};
\draw[blue,line width=1.15pt] plot coordinates { (0.00000000,2.00000000) (0.00002500,2.00000619) (0.00010000,2.00004901) (0.00022500,2.00016373)
(0.00039999,2.00038419) (0.00062496,2.00074275) (0.00089991,2.00127039) (0.00122480,2.00199664)
(0.00159960,2.00294967) (0.00202429,2.00415627) (0.00249880,2.00564185) (0.00302308,2.00743047)
(0.00359705,2.00954485) (0.00422062,2.01200637) (0.00489369,2.01483512) (0.00561614,2.01804985)
(0.00638783,2.02166802) (0.00720861,2.02570581) (0.00807831,2.03017813) (0.00899675,2.03509862)
(0.00996370,2.04047967) (0.01097895,2.04633246) (0.01204224,2.05266692) (0.01315331,2.05949179)
(0.01431186,2.06681463) (0.01551759,2.07464180) (0.01677016,2.08297854) (0.01806922,2.09182894)
(0.01941439,2.10119597) (0.02080528,2.11108151) (0.02224147,2.12148638) (0.02372252,2.13241033)
(0.02524796,2.14385209) (0.02681732,2.15580939) (0.02843010,2.16827900) (0.03008576,2.18125670)
(0.03178377,2.19473738) (0.03352356,2.20871503) (0.03530455,2.22318276) (0.03712614,2.23813286)
(0.03898771,2.25355678) (0.04088861,2.26944523) (0.04282820,2.28578816) (0.04480579,2.30257480)
(0.04682071,2.31979371) (0.04887225,2.33743277) (0.05095969,2.35547929) (0.05308230,2.37391995)
(0.05523933,2.39274091) (0.05743003,2.41192779) (0.05965362,2.43146575) (0.06190932,2.45133946)
(0.06419635,2.47153321) (0.06651390,2.49203087) (0.06886116,2.51281599) (0.07123733,2.53387178)
(0.07364156,2.55518116) (0.07607304,2.57672679) (0.07853093,2.59849112) (0.08101438,2.62045639)
(0.08352257,2.64260469) (0.08605463,2.66491795) (0.08860972,2.68737803) (0.09118700,2.70996668)
(0.09378561,2.73266563) (0.09640470,2.75545656) (0.09904342,2.77832116) (0.10170093,2.80124117)
(0.10437638,2.82419837) (0.10706893,2.84717461) (0.10977774,2.87015186) (0.11250197,2.89311219)
(0.11524080,2.91603784) (0.11799341,2.93891121) (0.12075897,2.96171486) (0.12353668,2.98443159)
(0.12632573,3.00704439) (0.12912533,3.02953650) (0.13193469,3.05189143) (0.13475303,3.07409292)
(0.13757958,3.09612504) (0.14041359,3.11797211) (0.14325431,3.13961879) (0.14610099,3.16105004)
(0.14895291,3.18225116) (0.15180936,3.20320779) (0.15466962,3.22390591) (0.15753301,3.24433186)
(0.16039883,3.26447234) (0.16326644,3.28431443) (0.16613515,3.30384556) (0.16900434,3.32305358)
(0.17187338,3.34192668) (0.17474163,3.36045346) (0.17760851,3.37862290) (0.18047341,3.39642439)
(0.18333576,3.41384770) (0.18619500,3.43088298) (0.18905057,3.44752079) (0.19190193,3.46375209)
(0.19474857,3.47956822) (0.19758996,3.49496092) (0.20042562,3.50992230) (0.20325507,3.52444487)
(0.20607782,3.53852154) (0.20889342,3.55214557) (0.21170144,3.56531062) (0.21450144,3.57801071)
(0.21729300,3.59024023) (0.22007573,3.60199394) (0.22284923,3.61326696) (0.22561312,3.62405476)
(0.22836705,3.63435315) (0.23111066,3.64415829) (0.23384360,3.65346668) (0.23656557,3.66227514)
(0.23927623,3.67058083) (0.24197528,3.67838122) (0.24466245,3.68567407) (0.24733744,3.69245747)
(0.25000000,3.69872981) (0.25264986,3.70448975) (0.25528678,3.70973624) (0.25791053,3.71446850)
(0.26052089,3.71868605) (0.26311763,3.72238863) (0.26570057,3.72557625) (0.26826951,3.72824918)
(0.27082426,3.73040791) (0.27336466,3.73205317) (0.27589054,3.73318592) (0.27840175,3.73380734)
(0.28089814,3.73391881) (0.28337959,3.73352192) (0.28584596,3.73261845) (0.28829713,3.73121038)
(0.29073300,3.72929987) (0.29315347,3.72688926) (0.29555844,3.72398104) (0.29794782,3.72057789)
(0.30032154,3.71668263) (0.30267953,3.71229822) (0.30502172,3.70742780) (0.30734805,3.70207460)
(0.30965848,3.69624201) (0.31195296,3.68993355) (0.31423144,3.68315283) (0.31649391,3.67590360)
(0.31874034,3.66818971) (0.32097069,3.66001511) (0.32318497,3.65138383) (0.32538315,3.64230002)
(0.32756525,3.63276791) (0.32973125,3.62279178) (0.33188116,3.61237603) (0.33401500,3.60152510)
(0.33613277,3.59024351) (0.33823450,3.57853583) (0.34032022,3.56640671) (0.34238994,3.55386082)
(0.34444371,3.54090290) (0.34648155,3.52753774) (0.34850350,3.51377015) (0.35050962,3.49960500)
(0.35249993,3.48504717) (0.35447450,3.47010158) (0.35643338,3.45477317) (0.35837661,3.43906693)
(0.36030426,3.42298782) (0.36221638,3.40654086) (0.36411305,3.38973105) (0.36599432,3.37256344)
(0.36786027,3.35504304) (0.36971095,3.33717490) (0.37154646,3.31896404) (0.37336685,3.30041552)
(0.37517221,3.28153437) (0.37696262,3.26232561) (0.37873814,3.24279426) (0.38049888,3.22294534)
(0.38224490,3.20278384) (0.38397629,3.18231474) (0.38569314,3.16154303) (0.38739553,3.14047363)
(0.38908356,3.11911150) (0.39075730,3.09746153) (0.39241687,3.07552861) (0.39406233,3.05331760)
(0.39569379,3.03083334) (0.39731134,3.00808065) (0.39891507,2.98506429) (0.40050508,2.96178902)
(0.40208147,2.93825956) (0.40364432,2.91448060) (0.40519374,2.89045679) (0.40672981,2.86619276)
(0.40825265,2.84169309) (0.40976235,2.81696233) (0.41125900,2.79200499) (0.41274271,2.76682555)
(0.41421356,2.74142845) (0.41635822,2.70455871) (0.41850288,2.66864890) (0.42064755,2.63369693)
(0.42279221,2.59970075) (0.42493687,2.56665841) (0.42708153,2.53456798) (0.42922619,2.50342763)
(0.43137085,2.47323554) (0.43351551,2.44399000) (0.43566017,2.41568933) (0.43780483,2.38833190)
(0.43994949,2.36191616) (0.44209415,2.33644062) (0.44423882,2.31190381) (0.44638348,2.28830435)
(0.44852814,2.26564091) (0.45067280,2.24391221) (0.45281746,2.22311703) (0.45496212,2.20325418)
(0.45710678,2.18432257) (0.45925144,2.16632112) (0.46139610,2.14924884) (0.46354076,2.13310476)
(0.46410162,2.12903591) (0.46568542,2.11788798) (0.46783009,2.10359766) (0.46997475,2.09023300)
(0.47211941,2.07779326) (0.47426407,2.06627774) (0.47640873,2.05568581) (0.47855339,2.04601688)
(0.48069805,2.03727041) (0.48284271,2.02944592) (0.48498737,2.02254298) (0.48713203,2.01656120)
(0.48927670,2.01150025) (0.49142136,2.00735985) (0.49356602,2.00413978) (0.49571068,2.00183986)
(0.49785534,2.00045996) (0.50000000,2.00000000) };
\draw[rust,densely dashed,line width=.95pt] plot coordinates { (0.00000000,2.00000000) (0.00002500,2.00000155) (0.00010000,2.00001225) (0.00022500,2.00004094)
(0.00039999,2.00009609) (0.00062496,2.00018582) (0.00089991,2.00031791) (0.00122480,2.00049983)
(0.00159960,2.00073870) (0.00202429,2.00104133) (0.00249880,2.00141422) (0.00302308,2.00186354)
(0.00359705,2.00239518) (0.00422062,2.00301469) (0.00489369,2.00372735) (0.00561614,2.00453814)
(0.00638783,2.00545171) (0.00720861,2.00647246) (0.00807831,2.00760448) (0.00899675,2.00885156)
(0.00996370,2.01021721) (0.01097895,2.01170467) (0.01204224,2.01331688) (0.01315331,2.01505651)
(0.01431186,2.01692595) (0.01551759,2.01892730) (0.01677016,2.02106241) (0.01806922,2.02333285)
(0.01941439,2.02573993) (0.02080528,2.02828470) (0.02224147,2.03096793) (0.02372252,2.03379015)
(0.02524796,2.03675165) (0.02681732,2.03985245) (0.02843010,2.04309234) (0.03008576,2.04647087)
(0.03178377,2.04998737) (0.03352356,2.05364093) (0.03530455,2.05743041) (0.03712614,2.06135446)
(0.03898771,2.06541154) (0.04088861,2.06959989) (0.04282820,2.07391754) (0.04480579,2.07836235)
(0.04682071,2.08293198) (0.04887225,2.08762393) (0.05095969,2.09243552) (0.05308230,2.09736391)
(0.05523933,2.10240609) (0.05743003,2.10755892) (0.05965362,2.11281912) (0.06190932,2.11818325)
(0.06419635,2.12364778) (0.06651390,2.12920904) (0.06886116,2.13486325) (0.07123733,2.14060654)
(0.07364156,2.14643493) (0.07607304,2.15234436) (0.07853093,2.15833069) (0.08101438,2.16438971)
(0.08352257,2.17051713) (0.08605463,2.17670863) (0.08860972,2.18295980) (0.09118700,2.18926624)
(0.09378561,2.19562346) (0.09640470,2.20202698) (0.09904342,2.20847227) (0.10170093,2.21495481)
(0.10437638,2.22147005) (0.10706893,2.22801345) (0.10977774,2.23458046) (0.11250197,2.24116656)
(0.11524080,2.24776722) (0.11799341,2.25437796) (0.12075897,2.26099429) (0.12353668,2.26761178)
(0.12632573,2.27422604) (0.12912533,2.28083268) (0.13193469,2.28742741) (0.13475303,2.29400594)
(0.13757958,2.30056407) (0.14041359,2.30709765) (0.14325431,2.31360257) (0.14610099,2.32007481)
(0.14895291,2.32651041) (0.15180936,2.33290549) (0.15466962,2.33925621) (0.15753301,2.34555886)
(0.16039883,2.35180976) (0.16326644,2.35800534) (0.16613515,2.36414211) (0.16900434,2.37021666)
(0.17187338,2.37622566) (0.17474163,2.38216588) (0.17760851,2.38803418) (0.18047341,2.39382751)
(0.18333576,2.39954290) (0.18619500,2.40517748) (0.18905057,2.41072849) (0.19190193,2.41619322)
(0.19474857,2.42156911) (0.19758996,2.42685365) (0.20042562,2.43204444) (0.20325507,2.43713917)
(0.20607782,2.44213564) (0.20889342,2.44703172) (0.21170144,2.45182538) (0.21450144,2.45651469)
(0.21729300,2.46109781) (0.22007573,2.46557299) (0.22284923,2.46993855) (0.22561312,2.47419293)
(0.22836705,2.47833465) (0.23111066,2.48236229) (0.23384360,2.48627456) (0.23656557,2.49007021)
(0.23927623,2.49374811) (0.24197528,2.49730719) (0.24466245,2.50074646) (0.24733744,2.50406501)
(0.25000000,2.50726203) (0.25264986,2.51033676) (0.25528678,2.51328851) (0.25791053,2.51611669)
(0.26052089,2.51882076) (0.26311763,2.52140025) (0.26570057,2.52385476) (0.26826951,2.52618396)
(0.27082426,2.52838759) (0.27336466,2.53046544) (0.27589054,2.53241736) (0.27840175,2.53424326)
(0.28089814,2.53594313) (0.28337959,2.53751698) (0.28584596,2.53896490) (0.28829713,2.54028703)
(0.29073300,2.54148353) (0.29315347,2.54255466) (0.29555844,2.54350068) (0.29794782,2.54432193)
(0.30032154,2.54501877) (0.30267953,2.54559161) (0.30502172,2.54604091) (0.30734805,2.54636716)
(0.30965848,2.54657089) (0.31195296,2.54665266) (0.31423144,2.54661308) (0.31649391,2.54645276)
(0.31874034,2.54617239) (0.32097069,2.54577265) (0.32318497,2.54525426) (0.32538315,2.54461798)
(0.32756525,2.54386458) (0.32973125,2.54299486) (0.33188116,2.54200964) (0.33401500,2.54090978)
(0.33613277,2.53969613) (0.33823450,2.53836959) (0.34032022,2.53693105) (0.34238994,2.53538145)
(0.34444371,2.53372170) (0.34648155,2.53195278) (0.34850350,2.53007564) (0.35050962,2.52809126)
(0.35249993,2.52600064) (0.35447450,2.52380477) (0.35643338,2.52150467) (0.35837661,2.51910136)
(0.36030426,2.51659585) (0.36221638,2.51398920) (0.36411305,2.51128244) (0.36599432,2.50847662)
(0.36786027,2.50557279) (0.36971095,2.50257200) (0.37154646,2.49947531) (0.37336685,2.49628378)
(0.37517221,2.49299848) (0.37696262,2.48962047) (0.37873814,2.48615080) (0.38049888,2.48259055)
(0.38224490,2.47894077) (0.38397629,2.47520253) (0.38569314,2.47137687) (0.38739553,2.46746487)
(0.38908356,2.46346756) (0.39075730,2.45938600) (0.39241687,2.45522123) (0.39406233,2.45097429)
(0.39569379,2.44664621) (0.39731134,2.44223802) (0.39891507,2.43775075) (0.40050508,2.43318540)
(0.40208147,2.42854300) (0.40364432,2.42382453) (0.40519374,2.41903099) (0.40672981,2.41416337)
(0.40825265,2.40922264) (0.40976235,2.40420977) (0.41125900,2.39912573) (0.41274271,2.39397147)
(0.41421356,2.38874791) (0.41635822,2.38092464) (0.41850288,2.37285115) (0.42064755,2.36452181)
(0.42279221,2.35593077) (0.42493687,2.34707194) (0.42708153,2.33793901) (0.42922619,2.32852541)
(0.43137085,2.31882429) (0.43351551,2.30882851) (0.43566017,2.29853064) (0.43780483,2.28792290)
(0.43994949,2.27699717) (0.44209415,2.26574493) (0.44423882,2.25415730) (0.44638348,2.24222490)
(0.44852814,2.22993794) (0.45067280,2.21728608) (0.45281746,2.20425843) (0.45496212,2.19084352)
(0.45710678,2.17702921) (0.45925144,2.16280265) (0.46139610,2.14815020) (0.46354076,2.13305738)
(0.46410162,2.12903591) (0.46568542,2.11788798) (0.46783009,2.10359766) (0.46997475,2.09023300)
(0.47211941,2.07779326) (0.47426407,2.06627774) (0.47640873,2.05568581) (0.47855339,2.04601688)
(0.48069805,2.03727041) (0.48284271,2.02944592) (0.48498737,2.02254298) (0.48713203,2.01656120)
(0.48927670,2.01150025) (0.49142136,2.00735985) (0.49356602,2.00413978) (0.49571068,2.00183986)
(0.49785534,2.00045996) (0.50000000,2.00000000) };
\fill[rust] (.25,2.50726203) circle (1.7pt);
\fill[blue] (.25,3.69872981) circle (1.7pt);
\node at (.25,1.58) {Energy cap $e$};
\end{scope}
\end{tikzpicture}
\caption{(a) Success under separate caps with unrestricted resources, at most two levels on either side, or a separable resource. (b) Gains over the separable bound in percentage points. Vertical lines in (b) mark perfect transmission. Dots show $e=1/4$. An AI-assisted Python script evaluates Eqs.~\eqref{eq:param} and~\eqref{eq:memory} and the separable formula.}
\label{fig:score}
\end{figure}

We count the local dimensions of a resource as the ranks of $\sigma_A$ and $\sigma_B$. These ranks include all shared classical flags. Uncorrelated local ancillas are free. The Schmidt number of a finite-dimensional mixed state is the smallest possible maximum Schmidt rank in a pure-state decomposition~\cite{TH}. Table~\ref{tab:rank} summarises the exact requirements proved in Secs.~\ref{sec:rank} and~\ref{sec:two}.
\begin{table}[htbp]
\centering
\caption{Smallest simultaneously attainable local support dimensions of a finite shared resource for $0<e\le\es$. The signal can be a qubit in each row.}
\label{tab:rank}
\small\renewcommand{\arraystretch}{1.13}
\begin{tabular*}{.96\linewidth}{@{\extracolsep{\fill}}llcc@{}}
\toprule
Energy constraint & Shared resource & Alice & Bob\\
\midrule
Separate caps & Unrestricted & 3 & 3\\
Separate caps & Schmidt number at most two & 3 & 4\\
Mean cap & Unrestricted & 2 & 2\\
\bottomrule
\end{tabular*}
\end{table}

\section{A dimension-independent upper bound}\label{sec:upper}
\subsection{Complementary subspaces}
We need a single correction for two operator inequalities. A change of scale makes the relevant subspaces orthogonal complements, without assuming that the excited blocks commute.

Fix $0<a<1$ and abbreviate $b=b(a)$, $\eta=1-a$, $r=\eta/(1+a)$. Then
\[
  (b-a)(b-1/a)=\eta^2,\qquad b>1/a>1+\eta .
\]
\noindent\bl{Lemma 1.} On any orthogonal sum of Hilbert spaces $\A P\oplus\A Q$, let $N$ be a self-adjoint involution on the whole space and $K$ one on $\A Q$. There exists a self-adjoint $M$ on $\A P$ with $\norm{M}\le\eta$ such that
\begin{equation}
  -\Lambda\ \le\ N+\diag(-M,\eta K)\ \le\ \Lambda,\qquad
  \Lambda=\diag(aI,bI).
  \label{eq:sand}
\end{equation}
\bl{Proof.} Write $P,Q$ for the projections onto $\A P,\A Q$, respectively. Let $V$ be the $+1$ eigenspace of $N$, with orthogonal projector $\Pi_V$. Define
\[
 R_K=((b-1)I-\eta K)((b+1)I-\eta K)^{-1},
 \qquad T=I_{\A P}\oplus (R_K/r)^{1/2}.
\]
Both $R_K$ and $T$ are positive and boundedly invertible. On the two possible spectral values of $K$, the identity $(b-a)(b-1/a)=\eta^2$ gives
\[
 R_K R_{-K}=\frac{(b-1)^2-\eta^2}{(b+1)^2-\eta^2}I=r^2 I.
\]
Let $H=P\Pi_{TV}P|_{\A P}$, $U=2H-I$ and
\begin{equation}
 M=f(U),\qquad f(u)=\frac{(1-a^2)u}{1+au^2}.
 \label{eq:f}
\end{equation}
Here $TV$ is closed and $0\le H\le I$. On $[-1,1]$ one has $\eta-f(u)=\eta(1-u)(1-au)/(1+au^2)$. Oddness gives $|f(u)|\le\eta$, with equality only at the two endpoints.

\bl{The upper inequality.} Write $D_+=\diag((1+a)I+M,(1+b)I-\eta K)>0$. We need $2\Pi_V\le D_+$. Conjugate by $D_+^{-1/2}$ and use $\norm{L}^2=\norm{L^*L}=\norm{LL^*}$ with $L=\sqrt2\,D_+^{-1/2}\Pi_V$. Equivalently $2\langle v,D_+^{-1}v\rangle\le\norm{v}^2$ for all $v=(p,q)\in V$. This reads
\[
 \left\langle p,\frac{\eta I-M}{(1+a)I+M}\,p\right\rangle\le\langle q,R_K q\rangle .
\]
Set $w=Tv$, $J=P|_{TV}:TV\to\A P$ and $g(u)=1+(\eta-f(u))/(r(1+a+f(u)))$. Since $\norm{w}^2=\norm p^2+\langle q,R_K q\rangle/r$ and $Jw=p$, the last inequality is $\langle Jw,g(U)Jw\rangle\le\norm w^2$. Here $g\ge1$ since $f\le\eta$ and $1+a+f\ge2a>0$. As $JJ^*=H$, the norm identity for $g(U)^{1/2}J$ reduces the claim to
\[
 g(U)^{1/2}H g(U)^{1/2}=g(U)H\le I.
\]
This follows by functional calculus from
\begin{equation}
 (1+a+f(u))\left[1-g(u)\frac{1+u}{2}\right]
     =\frac{a(1+a)u^2(1-u)}{1+au^2}\ge0 .
 \label{eq:slack}
\end{equation}
\bl{The lower inequality.} Replacing $(N,K)$ by $(-N,-K)$ sends $V$ to $V^\perp$ and $T$ to $T^{-1}$ by the product identity for $R_K$. Since $T=T^*$, $y\perp TV$ exactly when $Ty\perp V$. Bounded invertibility gives $T^{-1}V^\perp=(TV)^\perp$. Hence $H$ becomes $I-H$, $U$ becomes $-U$ and $M$ becomes $-M$. The upper inequality just proved gives the other half of \eqref{eq:sand} with the same $M$.\pfend

\subsection{The common receiver marginal}
Apply the lemma with $\A P=(\mathbb C\ket{0})\otimes B$ and $\A Q=S_{\rm exc}\otimes B$, where $S_{\rm exc}=(\mathbb C\ket{0})^\perp$ in $S$.
Set $A_0=P\Delta P$ on the ground block, $C=Q\Delta Q$ on the excited block, $d_P=\norm{A_0}_1/2$ and $d_Q=\norm C_1/2$. We identify the ground block with $B$. Alice's local trace-preserving map leaves Bob's marginal unchanged. Hence
\[
 \tr_S\Delta=0,\qquad A_0=-\tr_S C,\qquad d_P\le d_Q.
\]
The cross blocks vanish on tracing out $S$. The last inequality follows by duality against self-adjoint contractions on $B$.

Take $N=\sgn\Delta$, $K=\sgn C$, choosing either sign on null spaces so that both square to the identity. With $X=N+\diag(-M,\eta K)$ from \eqref{eq:sand},
\begin{align}
 D &\le D+\eta(d_Q-d_P)
 \le \tfrac12\tr(X\Delta)\nonumber\\
 &\le \tfrac12\tr(\Lambda(\rho_0+\rho_1))
 = a(1-\avg)+b\avg\le a(1-e)+be .\label{eq:chain}
\end{align}
Here $\tr(MA_0)\le 2\eta d_P$. The next inequality uses $\Lambda-X\ge0$ on $\rho_0$ and $\Lambda+X\ge0$ on $\rho_1$. All traces pair bounded operators with trace-class operators. The projection proof therefore covers infinite-dimensional Hilbert spaces directly.
Minimising over $a$ and using $D\le1$ gives the upper bound in Eq.~\eqref{eq:F}.

\section{Attaining the optimum}\label{sec:code}
\subsection{Equal input energies}
Use the basis $z,x,y$ on $B$. Fix $s\in[0,1]$, $c=\sqrt{1-s^2}$, $d=es$, $m=1-e-d\ge0$. Put
\[
 v_0=\sqrt{(1-s)/2}\,x+\sqrt{(1+s)/2}\,y,\qquad
 v_1=\sqrt{(1+s)/2}\,x+\sqrt{(1-s)/2}\,y.
\]
For $w_0=x,w_1=y$, take the unnormalised vectors and states
\[
 \ket{\psi_h}=\sqrt m\,\ket{0,z}+(-1)^h\sqrt e\,\ket{1,v_h},\qquad
 \rho_h=\pr{\psi_h}+d\pr{0,w_h}.
\]
Both message marginals are $\diag(1-e,e)$. The $B$ marginals coincide since $e(\pr{v_1}-\pr{v_0})=d(\pr{x}-\pr{y})$. Share a purification of this common marginal on $\mathbb C^3\otimes B$. For each input an isometry on Alice's support takes it to $\ket{\psi_h}\ket{0}_E+\sqrt d\,\ket{0,w_h}\ket{1}_E$ by Schmidt decomposition. Alice discards $E$ and sends $S$.

The two added projectors are mutually orthogonal and orthogonal to the span of the $\psi_h$. Their contribution to $D$ is $d$. Each $\psi_h$ has squared norm $1-d$ and their overlap is $m-ec$. The remaining difference has trace zero and squared Hilbert--Schmidt norm $2[(1-d)^2-(m-ec)^2]$. Its rank is at most two, giving
\begin{equation}
 D=d+\sqrt{(1-d)^2-(m-ec)^2}
  =d+\sqrt{d^2+2m(e+\sqrt{e^2-d^2})} .\label{eq:state}
\end{equation}
\newpage
This is precisely the distance obtained from the positive eigenvalues following Eq.~(30) of Ref.~\cite{RT}, with their $r=d$, $\omega=e$ and $a=m$. That encoding uses two excited message levels. Here the two amplitudes share one excited level and their labels lie in Bob's system. The new common memory marginal includes the off-diagonal term between $x$ and $y$. Its independence of $h$ permits the local implementation.

\subsection{Equality for every energy}
Let $0<a<1$. Choose the parameters in \eqref{eq:state} as follows.
\begin{equation}
 L=\sqrt{(1+a)^2+4a^2},\qquad (c,s)=\frac{(1+a,2a)}{L},\qquad
 e=\frac{2a^2}{1+c+a^2(1+2s+c)}. \label{eq:param}
\end{equation}
Then $a^2[2m+e(1-c)]=e(1+c)$, so $m>0$. The radical in \eqref{eq:state} is
\[
 \sqrt{e(1+c)[2m+e(1-c)]}=
 \tfrac12\left[\frac{e(1+c)}a+a(2m+e(1-c))\right].
\]
The two summands in brackets are equal. The term under the radical in $b(a)$ is $(1-a)^2L^2/a^2$. Using $(1+a)c+2as=L$ gives
\[
 D=a(1-e)+e\left[\frac{a+1/a}{2}
        +\frac{1/a-a}{2}c+(1-a)s\right]=a(1-e)+be .
\]
Attainment of one upper bound gives equality with the infimum. The continuous expression for $e$ in \eqref{eq:param} has endpoint values $0$ and $\es$, so it covers the intervening budgets. At $a=1$, $m=ec$ and the states are orthogonal. Their energy $\es$ works for every larger cap. Below $\es$, $b=1+\sqrt2(1-a)+O((1-a)^2)$ as $a\uparrow1$, so some line is strictly below one. At zero energy the states coincide and the infimum is zero. This completes Theorem 1.\pfend

For example, $a=3/5$ gives $b=9/5$, $s=3/5$, $c=4/5$, $m=3/5$ and $d=3/20$. At this point $e=1/4$ and $D=9/10$, giving the optimal correlator $9/5$. Appendix~\ref{app:example} gives an explicit encoder and decoder.

The budget $e(a)$ in \eqref{eq:param} is strictly increasing. At a contact point the derivative of the bounding line with respect to its parameter vanishes, so $1+(b'(a)-1)e(a)=0$. The function $b(a)$ is the larger eigenvalue of $\left(\begin{smallmatrix}a&1-a\\1-a&1/a\end{smallmatrix}\right)$ and is smooth on $(0,1)$ since the eigenvalues are distinct. Fix a unit top eigenvector $v$ at $a$. Its Rayleigh quotient touches $b$ from below, giving $b''(a)\ge 2|v_2|^2/a^3>0$ since $1-a\ne0$. Thus $e'(a)=e(a)^2b''(a)>0$.
\subsection{Unequal energies under a mean cap}\label{sec:asym}
For $0<e\le\es$ use the parameters of \eqref{eq:param}. With only $z,x$ on $B$, set $q_-=e-d$, $q_+=e+d$ and use
\begin{align*}
 \ket{p}&=\sqrt m\,\ket{0,z}+\sqrt{q_-}\,\ket{1,x},&
 \tau_0&=\pr{p}+2d\pr{0,x},\\
 \ket{q}&=\sqrt m\,\ket{0,z}-\sqrt{q_+}\,\ket{1,x},&
 \tau_1&=\pr{q}.
\end{align*}
The common $B$ marginal is $m\pr{z}+q_+\pr{x}$. Thus a shared qubit pair suffices by the same purification argument. On $\ket{0,z},\ket{1,x}$ the difference has diagonal entries $0,-2d$ and off-diagonal entry $\sqrt m(\sqrt{q_-}+\sqrt{q_+})$. The extra diagonal entry $2d$ on $\ket{0,x}$ gives
\[
 \tfrac12\norm{\tau_0-\tau_1}_1
 =d+\sqrt{d^2+m(\sqrt{q_-}+\sqrt{q_+})^2}=D.
\]
At $e=1/4$ this uses energies $1/10$ and $2/5$. Their mean is $1/4$. To meet separate caps, Alice and Bob can use a pre-shared fair bit to decide whether to swap the two labels in both encoding and decoding. Each sector contributes half the distance. Section~\ref{sec:two}.\ref{sec:enc} achieves the same effect with three levels on Alice's side.

\newpage
\section{Necessary local dimensions}\label{sec:rank}
\noindent\bl{Theorem 2.} For $0<e\le\es$ under separate input caps, any attaining strategy needs local support dimensions at least three on both sides. Under a mean cap alone, two on each side are optimal.

\subsection{Consequences of equality}
We may compress $B$ to the support of $\sigma_B$ because every receiver state is supported on $S\otimes\operatorname{supp}\sigma_B$. Write $t=\avg$ and $\ell_a(t)=a(1-t)+b(a)t$. For $e<\es$, choose $a$ from \eqref{eq:param}. Equality in \eqref{eq:chain} forces $t=e$, $d_P=d_Q$ and
\begin{equation}
  \tr(M A_0)=\eta\norm{A_0}_1. \label{eq:trace-eq}
\end{equation}
Call the ground directions in $\A P\cap V$ and $\A P\cap V^\perp$ \emph{uncoupled}. Their span is the largest subspace of the ground block that $N$ leaves invariant. Its orthogonal complement inside that block consists of the coupled directions and zero. The extreme eigenspaces of $M/\eta$ are precisely $\A P\cap V$ and $\A P\cap V^\perp$. Indeed, \eqref{eq:f} reaches $\pm\eta$ only at $u=\pm1$. A ground vector has compression eigenvalue $H=1$ or $0$ precisely when it belongs to $TV$ or $(TV)^\perp$, respectively. Both $T$ and $T^{-1}$ fix ground vectors. By \eqref{eq:trace-eq}, every positive or negative eigenvector of $A_0$ lies in the corresponding uncoupled space. This follows by diagonalising the trace-class $A_0$ and using $\norm{M/\eta}\le1$ term by term.

\bl{At the threshold.} Perfect success forces $t=\es$ by Theorem 1. Now $\ell_a(\es)-1=o(\eta)$ as $a\uparrow1$. Divide the nonnegative slacks in \eqref{eq:chain} by $\eta$ and take limits for fixed $N,K$. Then $d_P=d_Q$ and $\tr(M_* A_0)=\norm{A_0}_1$, where
\[
 R_K/r\ \longrightarrow\ \sqrt2 I-K,\qquad
 M/\eta\ \longrightarrow\ M_*=2U_*(I+U_*^2)^{-1}.
\]
Here $U_*$ uses the limiting transform. These are norm limits. For the only projection involved, write $\Pi_{TV}=J_T(J_T^*J_T)^{-1}J_T^*$ with $J_T=T|_V$. The limit of $T$ is boundedly invertible. Again the extreme eigenspaces correspond exactly to the uncoupled spaces.

\subsection{Counting the ground directions}
At any $0<t<1/2$ the optimum strictly exceeds $2\sqrt{t(1-t)}$. In \eqref{eq:state} start from $s=0$ at energy $t$ and differentiate on the right. The derivative is $t(1-\sqrt{t/(1-t)})>0$. At $s=0$ the distance is $2\sqrt{t(1-t)}$.

If $A_0=0$ then $C=0$ by $d_P=d_Q$. For either state, Schatten Cauchy--Schwarz on $P\sqrt{\rho_h}\sqrt{\rho_h}Q$ gives $\norm{P\rho_h Q}_1\le\sqrt{(1-q_h)q_h}$. Thus $D=\norm{P\Delta Q}_1\le2\sqrt{t(1-t)}$ by concavity, a contradiction. By the triangle inequality $2d_Q\le q_0+q_1$. If there were no coupled direction, $N$ would preserve the ground block and, by self-adjointness, the excited block. Then $D\le d_P+d_Q\le 2t<2\sqrt{t(1-t)}$.

Even with a mean cap alone, Bob therefore needs one uncoupled direction and one coupled direction. This proves the two-dimensional lower bound for Bob. The states $\tau_0,\tau_1$ in Sec.~\ref{sec:code} attain it.

Separate caps and $t=e$ force $q_0=q_1=e$. The nonzero traceless $A_0$ requires two orthogonal uncoupled ground directions, one of each sign. Some coupling is necessary, hence there must be a third direction. The ground block has dimension $\operatorname{rank}\sigma_B$. Purify $\sigma_{AB}$ by giving an extra register $E$ to Bob. The pure state across $A:BE$ has $\operatorname{rank}\sigma_{BE}=\operatorname{rank}\sigma_A$. Bob can tensor his original measurement with $I_E$, preserving the score and both energies. The lower bounds for Bob thus also apply to Alice.\pfend

\newpage
\section{Schmidt number two}\label{sec:two}
\noindent\bl{Theorem 3.} For separate caps $0<e\le\es$, a finite-dimensional shared state of Schmidt number at most two attaining the optimum must satisfy $\operatorname{rank}\sigma_B\ge4$. The signal dimension is unrestricted.

\bl{Proof.} Decompose the resource into finitely many pure components of Schmidt rank at most two, all with positive weight. Keep the channels fixed and choose the common optimal observable $N_{\rm obs}=\sgn\Delta$ for the aggregate pair. Its total score is $\tr(N_{\rm obs}\Delta)/2$. Component $i$ has mean energy $t_i$, distance $D_i$ and score at most $D_i$.

For $e<\es$, choose $a$ from \eqref{eq:param} and let $p_i$ denote the component weights and $\Delta_i$ the component differences. Then
\[
  \ell_a(e)=\sum_i p_i\,\tr(N_{\rm obs}\Delta_i)/2
     \le\sum_i p_i D_i \le\sum_i p_i\ell_a(t_i)=\ell_a(e).
\]
Thus every component score equals $D_i=\ell_a(t_i)$. In fact $t_i=e$. The smooth function $a'\mapsto\ell_{a'}(t_i)$ is minimised at $a$, whence $1+(b'(a)-1)t_i=0$. The same equation holds for $e$, and $b'(a)-1=-1/e\ne0$ gives uniqueness. At the threshold every component has perfect score, so $t_i\ge\es$ and averaging again forces $t_i=e$. Individual input energies may differ.

\subsection{The form of a rank-two component}
On the component support $B_i$ suppress $i$ and take $N=\sgn\Delta$. By the mean-cap argument in Sec.~\ref{sec:rank}, $A_0\ne0$ has uncoupled support and a coupled direction exists. The mean bound rules out $\dim B_i=1$. Thus $\dim B_i=2$, with one direction of each kind. Call them $x,z$ with $A_0=\zeta\pr{x}$, $\zeta\ne0$, and $N\ket{0,x}=\sgn(\zeta)\ket{0,x}$. In the following, ground vectors are identified with their labels.

Since $\tr C=-\zeta$ and $\norm C_1=|\zeta|$, $C$ is semidefinite. Choose $K=-\sgn(\zeta) I$ on the entire excited block. Since $Nx=\pm x$ and $N=N^*$, $Nz\perp x$. Put $\gamma=\norm{QNz}>0$, $\nu=QNz/\gamma$. Then $Nz=\alpha z+\gamma\nu$, where $\alpha$ is real with $|\alpha|<1$, and $N^2=I$ gives $N\nu=\gamma z-\alpha\nu$. The plane reduces $N$, as does the remaining excited space $W=\A Q\ominus\mathbb C\nu$. As $K$ is scalar, $W$ reduces both $\Lambda\pm X$. Their restrictions dominate $(b-1-\eta)I_W$, so the trace slack in \eqref{eq:chain} is at least $(b-1-\eta)\tr[\Pi_W(\rho_0+\rho_1)]/2$. This coefficient is positive and $(b-1-\eta)/\eta\to\sqrt2-1$. The slack vanishes in the interior and is $o(\eta)$ at threshold. Thus neither state has weight on $W$, and positivity removes all cross terms with $W$.

It follows that $C=-\zeta\pr{\nu}$ and $\tr_S\pr{\nu}=\pr{x}$, so $\nu\in S_{\rm exc}\otimes\mathbb C x$. On $x,z,\nu$, the $xz$ and $z\nu$ entries of $[N,\Delta]=0$ give
\[
  \gamma\Delta_{x\nu}=0,\qquad 2\alpha\Delta_{z\nu}=\gamma\zeta\ne0.
\]
Hence $\det(\Delta|_{\spann\{x,z,\nu\}})=-\zeta|\Delta_{z\nu}|^2\ne0$. A Hermitian contraction achieving the trace norm acts as the sign on every nonzero eigenspace. Indeed, each unit eigenvector with nonzero eigenvalue must have expectation $+1$ or $-1$ with the matching sign. The common $N_{\rm obs}$ therefore agrees with $N$ on all three vectors.

\subsection{Opposite signs cannot share a direction}
The weighted mean of $\zeta_i$ is zero by equal total input energies. For opposite signs $i,j$, the eigenvectors $x_i,x_j$ of $N_{\rm obs}$ are orthogonal, hence $\nu_i\perp\nu_j$. Write $N_{\rm obs}z_i=\alpha_i z_i+\gamma_i\nu_i$ with $|\alpha_i|<1$. Taking inner products with $x_j$ gives $(\alpha_i-\sgn \zeta_j)\langle x_j,z_i\rangle=0$ by self-adjointness. Thus $x_j\perp z_i$ and likewise $x_i\perp z_j$. The observable is isometric on the span of these component supports because its square fixes them. Hence $\langle z_i,z_j\rangle=\alpha_i\alpha_j\langle z_i,z_j\rangle$. Since $|\alpha_i\alpha_j|<1$, the inner product vanishes. All four orthogonal vectors lie in the aggregate marginal support.\pfend

\newpage
In particular, a strategy of Schmidt number two cannot saturate the bound if the energy caps must hold separately inside every component of its rank-two decomposition. In that case the argument forces each component to have $q_0=q_1=e$, contradicting Theorem 2.

\subsection{An attaining resource of local dimensions three and four}\label{sec:enc}
Storing a shared bit on both sides in Sec.~\ref{sec:code}.\ref{sec:asym} would require four levels each. Nonorthogonal labels save Alice one level, attaining the second row of Table~\ref{tab:rank}.

Let $q_\pm=e\pm d$, $\kappa=\sqrt{q_-/q_+}$ and $\lambda=\sqrt{1-\kappa^2}$. Here $0<e\le\es$ and the parameters are those of \eqref{eq:param}, including the endpoint $a=1$. Give Bob an orthonormal basis $z_0,x_0,z_1,x_1$. On Alice's side choose unit vectors $v_0,v_1$ orthogonal to a unit vector $z$, with $\langle v_0,v_1\rangle=-\kappa$. Prepare
\[
  \sigma_{AB}=\tfrac12\sum_{j=0}^1\pr{\Psi_j},\qquad
  \ket{\Psi_j}=\sqrt m\,\ket{z,z_j}+\sqrt{q_+}\,\ket{v_j,x_j}.
\]
Bob can project onto either sector to recover a pure state of Schmidt rank two, so the mixture has Schmidt number exactly two. Alice's marginal has rank three and Bob's has rank four. On input $h$, apply the following isometry into the message qubit $S$ and an environment qubit $E$.
\[
 z\mapsto\ket{0,0},\qquad
 v_h\mapsto\kappa\ket{1,0}+\lambda\ket{0,1},\qquad
 v_{1-h}\mapsto-\ket{1,0}.
\]
The three images have the same Gram matrix as their preimages, so this prescription is consistent and preserves inner products. Alice discards $E$. In sector $j=h$ Bob receives $\tau_0$ of Sec.~\ref{sec:code} with labels $z_j,x_j$. In the other sector he receives $\tau_1$. Indeed the lost excitation has weight $q_+\lambda^2=2d$. Each input has total energy $(q_-+q_+)/2=e$. A single block-diagonal measurement uses opposite decisions in the two sectors, attaining \eqref{eq:state}.

Combining Theorems 2 and 3, the pair $(3,4)$ is coordinatewise minimal. The decomposition into finitely many pure states was used to take averages of nonnegative slacks. The same lower bound holds for the trace-norm closed convex hull of pure states of Schmidt rank at most two. Indeed, after restricting to the separable supports of the trace-class marginals, such a state is a probability integral over these pure states~\cite{Shirokov}. The channels and expectations commute with this integral. Each equality of nonnegative slacks holds almost everywhere. The component memory supports are contained in the aggregate support almost everywhere, by testing its orthogonal complement. Since $\zeta_i=\tr A_{0,i}$ is nonzero almost everywhere and has integral zero, both signs occur on sets of positive measure. Choose one component of each sign from the full-measure set where equality and support inclusion hold. This gives the same four orthogonal vectors.

\section{Exact performance with two local levels}\label{sec:mem}

How close can two shared qubits come to the unrestricted score? The constructions in Refs.~\cite{DA,RT} give a candidate curve. We prove that it is optimal.

\noindent\bl{Theorem 4.} Suppose $q_0,q_1\le e$ and at least one of $\sigma_A,\sigma_B$ has rank at most two. Set $e_2=2\sqrt3-3$. For $0\le e\le e_2$, the maximum distance is
\begin{equation}
 \begin{split}
 F_2(e)&=\max_{0\le d\le e} R_e(d),\\
 R_e(d)&=\frac d2+\sqrt{(1-d/2)^2-O_e(d)^2},\\
 O_e(d)&=\sqrt{(1-e)(1-e-d)}-\sqrt{e^2-d^2}.
 \end{split}
 \label{eq:memory}
\end{equation}
For $e\ge e_2$, $F_2(e)=1$. Perfect transmission first occurs at $e_2$. A qubit signal and two shared qubits attain these values. The maximum in \eqref{eq:memory} has a unique interior maximiser when $0<e<e_2$.

\newpage
\subsection{Reduction to a pure preparation}
It suffices to bound the case $\dim B=2$ by compression, padding and the purification argument of Sec.~\ref{sec:rank}. First fix a finite signal space. Optimise over pairs of states with equal memory marginal and the two caps. Each pair is achievable by purifying that marginal on a qubit and applying local channels, as in Sec.~\ref{sec:code} and Ref.~\cite{DA}, Appendix B.

The distance is continuous and convex on this compact convex set, so some extreme pair maximises it. If the two ranks are $r_0,r_1$, Hermitian perturbations within the supports have $r_0^2+r_1^2$ real parameters. There are two trace constraints, three traceless memory equalities and at most two active energy constraints. More than seven parameters would give a nonzero homogeneous perturbation. Both signs preserve positivity on the supports and all inactive inequalities for sufficiently small amplitude, contradicting extremality. Hence $r_0^2+r_1^2\le7$. After interchanging the inputs we have $\rho_0=\pr{\psi}$.

\subsection{A lower bound on the overlap}
Write $G_i$ for the ground block and $T_i=\tr_S(Q\rho_i Q)$. Thus $G_0+T_0=G_1+T_1$. Choose a basis $z,x$ of $B$ with $P\psi=\sqrt{1-q_0}\ket{0,z}$. Put
\[
 G_1=\begin{pmatrix}a_1&c\\\overline c&d\end{pmatrix},\qquad
 a_1=1-q_1-d,\quad h=|c|^2,\quad g=1-e,\quad A=g-d .
\]
The $xx$ entry gives $d\le q_0$ since $(T_0)_{xx}=(T_1)_{xx}+d$. Thus $a_1\ge A=1-e-d\ge 1-2e>0$ for $e\le e_2$. Extract the vector $\phi=\rho_1\ket{0,z}/\sqrt{a_1}$. Cauchy--Schwarz for the positive form of $\rho_1$ gives $\pr{\phi}\le\rho_1$. The ground coefficients of $\phi$ are $\sqrt{a_1}$ and $\overline c/\sqrt{a_1}$, so
\[
 s=\norm{\phi}^2\le a_1+h/a_1+q_1\le1-d+h/A .
\]

Let $\delta=\norm{T_1-T_0}_1/2$. Measure the sign of $T_1-T_0$ on $B$ with projections $E_j$, and put $p_{ij}=\tr(E_jT_i)$. In each sector the squared excited norms of $\psi,\phi$ are respectively $p_{0j}$ and at most $p_{1j}$. Hence
\[
 |\langle Q\psi,Q\phi\rangle|\le\sum_j\sqrt{p_{0j}p_{1j}}
       \le\sqrt{\avg^2-\delta^2}.
\]
The last step is the triangle inequality for the vectors $(\sqrt{p_{0j}p_{1j}},|p_{0j}-p_{1j}|/2)$, whose lengths sum to $\avg$. Half the trace norm of $G_0-G_1$ dominates half its eigenvalue separation. Squaring gives $\delta^2\ge [d+(q_1-q_0)/2]^2+h$, whence
\[
 |\langle Q\psi,Q\phi\rangle|^2
 \le(q_0-d)(q_1+d)-h\le e^2-d^2-h .
\]
Set $L=\sqrt{gA}$, $v=\sqrt{e^2-d^2}$ and $y=\sqrt{v^2-h}$. The last bound gives $v^2-h\ge|\langle Q\psi,Q\phi\rangle|^2\ge0$, so $y$ is real. Then
\[
 L^2-v^2=(d-g/2)^2+(3-6e-e^2)/4\ge0
\]
for $e\le e_2$. The ground overlap is $\sqrt{(1-q_0)a_1}\ge L$, so $|\langle\psi,\phi\rangle|\ge L-y\ge0$.

\subsection{Eliminating the off-diagonal entry}
Since $\rho_0$ is pure, $\Delta$ has at most one positive eigenvalue. Its trace is zero, so $D=\lambda_{\max}(\Delta)\le\lambda_{\max}(\pr{\psi}-\pr{\phi})$. The latter eigenvalue is the larger root of $(1-\lambda)(\lambda+s)=|\langle\psi,\phi\rangle|^2$, with the other root nonpositive. This follows by restriction to the span of the two vectors, with a zero eigenvalue added if they are collinear. Consequently, writing $w=D+1-d$,
\begin{equation}
 (L-y)^2\le (1-D)(D+s)\le (1-D)(w+h/A).
 \label{eq:overlap}
\end{equation}
\newpage
The term $h$ can increase the right side, but the overlap on the left increases sufficiently to compensate. Indeed, $0\le y\le v\le L$, $w\ge g$ and $(v+y)(L-v)\le 2v(L-v)\le L^2\le wA$. Since $L\ge y$, we have $2L-v-y\ge L-v$. Hence
\[
 w[(L-y)^2-(L-v)^2]
 =w(v-y)(2L-v-y)\ge (h/A)(L-v)^2 ,
\]
using $h=(v-y)(v+y)$. Multiply \eqref{eq:overlap} by $w$ and cancel $w+h/A>0$ to obtain
\begin{equation}
 (1-D)(D+1-d)\ge(L-v)^2=O_e(d)^2 .
 \label{eq:reduced}
\end{equation}
Solving the quadratic gives $D\le R_e(d)$. This comparison does not assume that $G_0$ and $G_1$ commute.

For arbitrary $S$, take increasing finite-rank signal projections $P_n$ containing the ground direction and exhausting the supports of both signal marginals. These supports are separable. Replace each state by
\[
 (P_n\otimes I)\rho_i(P_n\otimes I)
   +\pr{0}\otimes\tr_S[(P_n^\perp\otimes I)\rho_i(P_n^\perp\otimes I)] .
\]
This preserves the memory marginal, never increases excitation and converges in trace norm to $\rho_i$. The finite-dimensional bound is uniform in $n$ and passes to the limit.

\subsection{Attainment and the second threshold}
Use the two-qubit family of Refs.~\cite{DA,RT}, with phases chosen as follows. Put $u_\pm=(e\pm d)/2$ and take
\begin{align*}
 \psi&=\sqrt g\,\ket{0,z}+\sqrt{u_-}\ket{1,z}+\sqrt{u_+}\ket{1,x},\\
 \phi&=\sqrt{g-d}\ket{0,z}-\sqrt{u_+}\ket{1,z}-\sqrt{u_-}\ket{1,x},\\
 \rho_0&=\pr{\psi},\qquad \rho_1=\pr{\phi}+d\pr{0,x}.
\end{align*}
Both energies are $e$. The two memory marginals have diagonal $(g+u_-,u_+)$ and common off-diagonal entry $\sqrt{u_-u_+}$. The extra record $\ket{0,x}$ is orthogonal to both vectors, $s=1-d$ and $\langle\psi,\phi\rangle=L-v$. Thus the positive eigenvalue equals $R_e(d)$. The parameter is $r=d$ in Ref.~\cite{RT}, Eq.~(27), and $p=(e-d)/(2e)$ for $e>0$ in Ref.~\cite{DA}, Appendix C. Below $e_2$ the overlap is strictly positive for every $d$. At $e=e_2$ the choice $d=g/2=2-\sqrt3$ makes it zero. This protocol works for all larger caps.

\subsection{Locating the maximum}
Fix $0<e<e_2$. On $0<d<e$,
\[
 O_e''(d)=\frac{e^2}{(e^2-d^2)^{3/2}}-\frac{\sqrt g}{4(g-d)^{3/2}}>0 .
\]
Indeed $(e^2-d^2)/(g-d)\le2e^2/g$ since $e\le g$. Therefore
\[
 \left(\frac{e^2-d^2}{g-d}\right)^{3/2}
 \le \frac{2\sqrt{2}\,e^3}{g^{3/2}}<\frac{4e^2}{\sqrt g}
\]
as $e<g$. Put $X=1-d/2$ and $Z=\sqrt{X^2-O_e^2}>0$. Differentiation gives
\[
 R_e''= -\frac{(X O_e'-X'O_e)^2}{Z^3}-\frac{O_e O_e''}{Z}<0 .
\]
The derivative starts at $(1-\sqrt{e/g})/2>0$ and tends to $-\infty$ as $d\uparrow e$. Hence the maximiser is unique and interior.\pfend
\newpage
\section{Discussion}\label{sec:discussion}

\subsection{A quantitative test of local memory}
At $e=1/4$ the best success probabilities under separate caps are
\begin{center}
\begin{tabular*}{.86\linewidth}{@{\extracolsep{\fill}}lr@{}}
\toprule
Shared resource & Success probability\\
\midrule
Separable & $93.301270\%$\\
At least one local support of dimension at most two & $93.808532\%$\\
Unrestricted & $95.000000\%$\\
\bottomrule
\end{tabular*}
\end{center}
The two-level restriction costs $1.191468$ percentage points. For a direct check, define $H_D(d)=(1-D)(D+1-d)-O_e(d)^2$. This function is strictly concave in $d$ here. Take $d_0=0.0933656334$, $D_-=0.87617064445$ and $D_+=0.87617064446$. The three signs
\[
 H_{D_-}(d_0)>0,\qquad
 H_{D_+}(d_0)+H_{D_+}'(d_0)(u-d_0)<0\quad(u=0,1/4)
\]
can be checked by rational arithmetic. In detail, set $C(d)=g(g-d)(e^2-d^2)$. The tangent at $d_0$ evaluated at $u$ is $r+s\sqrt{C(d_0)}$, where
\begin{align*}
 r&=(1-D)(D+1-d_0)-g(g-d_0)-(e^2-d_0^2)+(D-e+2d_0)(u-d_0),\\
 s&=2+\frac{C'(d_0)}{C(d_0)}(u-d_0).
\end{align*}
For $(D,u)=(D_-,d_0),(D_+,0),(D_+,1/4)$ one has $r<0<s$. The signs of $s^2 C(d_0)-r^2$ are respectively $+,-,-$. Thus the upper tangent is negative on the entire interval, proving $D_-<F_2(1/4)<D_+$. The calculation does not rely on the convergence of an iterative search.

A true success probability above $(1+D_+)/2$ at these caps certifies local support ranks of at least three on both sides, including all shared records. This does not certify Schmidt number three, since the protocol of Sec.~\ref{sec:two}.\ref{sec:enc} reaches $95\%$ with Schmidt number two. In an experiment one must allow for uncertainty in both success and energy. A lower confidence bound on success must exceed the two-level limit evaluated at a valid upper bound on the energy caps, with joint statistical coverage.

\subsection{The role of the two caps}
A shared qubit pair already attains $95\%$ at mean energy $1/4$ by using $1/10$ and $2/5$ on the two inputs. A private fair swap of the inputs gives the same mixture for either message. A shared record restores the original score, with a corresponding cost in local support. For $\es<e<e_2$, the unrestricted strategy is already perfect, while Theorem 4 still requires three local levels on both sides for perfect transmission.

\subsection{Unequal prior probabilities}
For a prior $p$ on input zero, $Y=p\rho_0-(1-p)\rho_1$ satisfies $\tr_S Y=(2p-1)\sigma_B$. Lemma 1 still applies to the two signs. Now $\norm{PYP}_1\le\norm{QYQ}_1+|2p-1|$. Repeating the trace comparison with $t_p=pq_0+(1-p)q_1$ gives
\[
 \norm Y_1\le a(1-t_p)+b(a)t_p+(1-a)|2p-1|.
\]
The extra term comes from the nonzero marginal. Tightness for general priors, the full binary behaviour region and randomness certification remain separate questions.
\newpage
\begingroup
\linespread{1.00}\fontsize{10.6pt}{13.1pt}\selectfont
\setlength{\parskip}{1.2pt plus .3pt}
\section*{Methods and verification}
The proofs are analytic. OpenAI ChatGPT (GPT-6.3) was used to develop the operator inequality, analyse equality, derive the two-level bound and test possible counterexamples. A review generated with Gemini 4 Neon suggested investigating the two-qubit penalty by alternating semidefinite optimisation. The calculations used Python, NumPy, SymPy, CVXPY and Clarabel. At $e=1/4$ the best retained scores with two memory levels for signal dimensions two through four, using both real and complex matrices, agreed with Theorem 4 within $10^{-6}$ in success probability. These searches can converge to local optima. The upper bound and the numerical enclosure in Sec.~\ref{sec:discussion} are independent of them.

A partial Lean 4.12.0 formalisation checks the quadratic-form estimates given spectral coordinates and projection identities, scalar attainment relations and the reduction from \eqref{eq:overlap} to \eqref{eq:memory}. The operator constructions, trace-class arguments, extremal reduction, overlap bound and dimension proofs remain analytic. The verification record specifies the hypotheses supplied to each check. In total, 31 declarations compiled with 16 dependency reports. This count includes helper results.

\subsection*{Numerical cross-checks}
For each fixed binary effect $M$, we maximised $\tr[M(\rho_0-\rho_1)]$ over positive unit-trace states with equal memory marginals and the required caps. We then replaced $M$ by the positive spectral projection of the difference. With memory dimension fixed at two, the separate-cap search used 25 random initial projectors for each case and at most 40 iterations per start. In the real qubit sweep the preceding energy also supplied a starting measurement. The mean-cap control used 15 random starts.

\begin{center}
\begin{tabular*}{.86\linewidth}{@{\extracolsep{\fill}}lrr@{}}
\toprule
Signal dimension at $e=1/4$ & Real matrices & Complex matrices\\
\midrule
2 & $0.938085315$ & $0.938085312$\\
3 & $0.938085319$ & $0.938085314$\\
4 & $0.938085314$ & $0.938085321$\\
\bottomrule
\end{tabular*}
\end{center}
Entries are numerical success estimates for separate caps. The mean-cap control gave $0.949999990$. Retained candidates required optimal solver status and maximum feasibility residual at most $10^{-7}$. Across 18 searches the solver reported 631 inaccurate statuses. These iterates were excluded from the reported scores. One run stopped early on a solver or residual check. The archived results include these counts and the winning residuals. No floating-point score is used as a certificate.

\section*{Data availability}
The proofs and the arithmetic for the quarter-energy comparison are given in the text. The accompanying archive, \emph{Verification software for optimal entanglement-assisted transmission of one bit}, version 1.2, contains the Python and Lean sources, figure data and run records. No experimental data were collected.

\section*{AI Use Disclosure}
As part of an independent research programme in theoretical physics, the author developed a framework for studying how physical records persist and influence later interactions. This work arose from asking how well two histories could be distinguished after replacing the original carrier of a record. The author directed the investigation and chose to pursue the resulting quantum information problem as a separate study.

OpenAI ChatGPT (GPT-6.3), including coding tools, generated the main proof proposals and much of the manuscript and assisted with literature searches, software, figures and internal checks. Gemini 4 Neon reviewed two drafts and suggested a numerical search. These model-assisted checks do not constitute independent human verification or peer review.\par
\endgroup

\newpage

\appendix
\renewcommand{\thesubsection}{\arabic{subsection}}
\titleformat{\section}{\normalfont\bfseries\large\centering}{Appendix \thesection.}{.6em}{}
\section{An independent bound for perfect transmission}\label{app:threshold}
In finite dimensions a direct overlap argument gives the threshold without Lemma 1.

Write $G_h$ for the ground block of $\rho_h$ and $T_h$ for its excited block traced over the transmitted system. Both are positive operators on $B$, and $G_h+T_h$ is independent of $h$. Set
\[
  t=\tfrac12\tr(T_0+T_1),\qquad
  d=\tfrac12\norm{G_0-G_1}_1=\tfrac12\norm{T_0-T_1}_1.
\]
Purify each $\rho_h$ in a common, sufficiently large auxiliary space. Its ground component is a purification of $G_h$ with squared norm $\tr G_h$. By rotating the auxiliary space separately for each input we may choose this component to be the vectorisation of $X_h=\sqrt{G_h}$ in the same basis. If the receiver can distinguish the states perfectly, their supports are orthogonal. Every such pair of purifications has zero overlap. The excited components must therefore cancel the ground overlap exactly.

\subsection{How much overlap must be cancelled?}
Let $Z=X_0-X_1$. With $J=\sgn Z$, trace duality and cyclicity give
\[
  2d\ \ge\ \tr J(X_0^2-X_1^2)
      =\tr |Z|(X_0+X_1)\ \ge\ \tr Z^2 .
\]
For the last inequality, take an eigenvector of $Z$ of eigenvalue $\mu$. The expectation of $X_0+X_1$ is at least $|\mu|$ since both $X_h$ are positive. Expanding $\tr Z^2$ yields
\[
    \tr(X_0X_1)\ \ge\ 1-t-d .
\]
\subsection{How much cancellation can the excited part supply?}
Use the two spectral projections separating positive from negative values of $T_0-T_1$, assigning the kernel to either outcome. Let $p_{hj}$ be the squared norm of the part of the excited purification in outcome $j$ on $B$. Then
\[
  \sum_j(p_{0j}+p_{1j})/2=t,\qquad
  \sum_j |p_{0j}-p_{1j}|/2=d.
\]
The absolute excited overlap is at most $\sum_j\sqrt{p_{0j}p_{1j}}$ by Cauchy--Schwarz in each sector. The vectors $(\sqrt{p_{0j}p_{1j}},|p_{0j}-p_{1j}|/2)$ have lengths $(p_{0j}+p_{1j})/2$. The triangle inequality therefore bounds that overlap by $\sqrt{t^2-d^2}$.

Exact cancellation requires
\[
  1-t\le d+\sqrt{t^2-d^2}\le\sqrt2\,t,
  \qquad t\ge\frac{1}{1+\sqrt2}=\sqrt2-1 .
\]
At threshold, equality forces $d=t/\sqrt2$, as in Sec.~\ref{sec:code} at $a=1$.
\newpage
\section{An explicit encoder and decoder at \texorpdfstring{$e=1/4$}{e = 1/4}}\label{app:example}
For the protocol of Sec.~IV, put $\ket{\pm}=(\ket{x}\pm\ket{y})/\sqrt2$. Alice and Bob share
\[
  \ket{\Omega}=\big(\sqrt{12}\ket{z,z}+\sqrt6\ket{+,+}+\sqrt2\ket{-,-}\big)/\sqrt{20}.
\]
Given $h$, set $\epsilon_h=(-1)^h$. Alice maps her three basis states to a signal and an environment by
\[
 \ket z\mapsto\ket{0,0},\quad
 \ket{+}\mapsto(\epsilon_h\sqrt3\ket{1,0}+\ket{0,1})/2,\quad
 \ket{-}\mapsto(-\ket{1,0}+\epsilon_h\sqrt3\ket{0,1})/2.
\]
These images are orthonormal. Alice sends the signal and discards the environment. In the ordered basis $(\ket{0,z},\ket{1,x},\ket{1,y})$, define
\[
 \psi_0=(\sqrt{12},1,2)^{\mathsf T}/\sqrt{20},\qquad
 \psi_1=(\sqrt{12},-2,-1)^{\mathsf T}/\sqrt{20}.
\]
Bob receives $\rho_h=\pr{\psi_h}+(3/20)\pr{0,w_h}$ with $w_0=x,w_1=y$. Both signal states are $\diag(15,5)/20$ and the reduced memory state is independent of $h$. Either system on its own therefore permits only a random guess. Measuring the pair in the product basis gives outcome probabilities $(12,3,0,0,1,4)/20$ or $(12,0,3,0,4,1)/20$ in the order $0z,0x,0y,1z,1x,1y$. Guessing the more likely input at each outcome succeeds with probability $13/20$.

Instead, on the three-dimensional span above, measure along the orthonormal vectors
\[
 r_0=(\sqrt{12},2,3)^{\mathsf T}/5,\qquad
 r_1=(\sqrt{12},-3,-2)^{\mathsf T}/5
\]
and their orthogonal complement. Group the outcomes $r_h$ and $\ket{0,w_h}$ into decision $h$. Assign the remaining directions arbitrarily to complete the binary measurement. These directions have zero weight on both inputs. For each $h$,
\[
 |\langle r_h,\psi_h\rangle|^2=\frac{20^2}{25\cdot20}=\frac{16}{20},
 \qquad |\langle r_{1-h},\psi_h\rangle|^2=\frac{5^2}{25\cdot20}=\frac{1}{20}.
\]
The correct outcomes thus have total probability $(16+3)/20=19/20$. Conversely, \eqref{eq:chain} at $a=3/5$, $b=9/5$ gives $D\le(3/5)(3/4)+(9/5)(1/4)=9/10$, hence $\score\le19/20$.
\small
\hyphenation{arXiv}


\begin{thebibliography}{9}
\bibitem{VH} T. Van Himbeeck, E. Woodhead, N. J. Cerf, R. Garc\'ia-Patr\'on, and S. Pironio, Semi-device-independent framework based on natural physical assumptions, \href{https://doi.org/10.22331/q-2017-11-18-33}{Quantum \textbf{1}, 33 (2017)}.
\bibitem{DA} R. D'Avino, G. Senno, M. Alimuddin, and A. Ac\'in, Entanglement in the energy-constrained prepare-and-measure scenario: applications to randomness certification and channel discrimination, \href{https://arxiv.org/abs/2510.27559v4}{arXiv:2510.27559v4 [quant-ph]} (2026), Sec.~3, Eq.~(6), Fig.~3 and Appendices B and C, especially Eqs.~(57)--(65).
\bibitem{RT} C. Roch i Carceller and A. Tavakoli, The role of entanglement in energy-restricted communication and randomness generation, \href{https://doi.org/10.1088/2058-9565/ae4d80}{Quantum Sci. Technol. \textbf{11}, 025020 (2026)}, \href{https://arxiv.org/abs/2510.27473v1}{arXiv:2510.27473v1}, Eqs.~(24)--(30) and subsequent eigenvalues in the preprint.
\bibitem{RWAF} S. K. Ranu, L. Wooltorton, A. A. Abbott, and O. Fawzi, Randomness can be certified in energy-constrained semi-device-independent scenarios, \href{https://arxiv.org/abs/2608.27357v1}{arXiv:2608.27357v1 [quant-ph]} (2026), Appendix D, Eq.~(D1) and Fig.~5.
\bibitem{Watrous} J. Watrous, \href{https://cs.uwaterloo.ca/~watrous/TQI/}{\textit{The Theory of Quantum Information}} (Cambridge University Press, Cambridge, 2018), Chaps.~2 and~3.
\bibitem{TH} B. M. Terhal and P. Horodecki, Schmidt number for density matrices, \href{https://doi.org/10.1103/PhysRevA.61.040301}{Phys. Rev. A \textbf{61}, 040301(R) (2000)}.
\bibitem{Shirokov} M. E. Shirokov, Schmidt number and partially entanglement-breaking channels in infinite-dimensional quantum systems, \href{https://doi.org/10.1134/S0001434613050143}{Math. Notes \textbf{93}, 766 (2013)}, Prop.~3(A).
\end{thebibliography}
\end{document}